\documentclass[11pt,letterpaper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\DeclareMathOperator{\tr}{tr}
\newcommand{\Hp}{\C_+}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\F}{\mathcal F}
\title[A boundary limit for Suzuki's canonical system]{A boundary limit for Suzuki's arithmetic canonical system}
\author{Will Howe}
\email{howew@purdue.edu}
\author{Grant Huffman}
\email{huffma97@purdue.edu}
\author{Jensen Kohlmeyer}
\email{jenwin@purdue.edu}
\author{Liam Kruer}
\email{kruerl@purdue.edu}
\thanks{Prepared with AI assistance from OpenAI Codex in mathematical exploration,
checking, and manuscript preparation.}
\date{November 7, 2026}
\begin{document}
\begin{abstract}
For the shifted Riemann xi-function, we prove the large-radius boundary
limit of Suzuki's arithmetic canonical system. The proof applies to every
positive shift for which the reflected quotient is pole-free in the upper
half-plane and the two entire functions have no common zero. It therefore
applies unconditionally to shifts at least one half, including Suzuki's
original range greater than one. We give the weak-kernel construction
needed at the smaller shifts, two integral identities for its positive
determinant ratio, and decay estimates faster than every fixed exponential
in logarithmic radius. The hypotheses on the shift are retained throughout.
\end{abstract}
\maketitle

\section{Statement and normalization}

Write
\[
 \xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s),\qquad
 s_0=\tfrac12+\omega,\qquad E(z)=\xi(s_0-iz),
\]
and put $F^\sharp(z)=\overline{F(\bar z)}$ for an entire function $F$.
Fix $\omega>0$ and assume
\begin{equation}\label{eq:hyp}
 E^\sharp/E\text{ is pole-free in }\Hp,
 \qquad E\text{ and }E^\sharp\text{ have no common zero}.
\end{equation}
The functional equations for $\xi$ give
$E^\sharp(z)=E(-z)$ and
\[
 \Theta(z):=\frac{E^\sharp(z)}{E(z)}
 =\frac{\xi(1/2-\omega-iz)}{\xi(1/2+\omega-iz)}.
\]
Both conditions in \eqref{eq:hyp} hold for $\omega\geq1/2$, since the
zeros of $\xi$ lie in $0<\Re s<1$. For smaller shifts they are assumptions.

Here is a definition of the arithmetic system which also specifies the
meaning of its determinant ratio when its kernel is weakly singular.
Let $\mu$ be the M\"obius function and set
\begin{align*}
 c_\omega(n)&=n^\omega\sum_{d\mid n}\frac{\mu(d)}{d^{2\omega}},\\
 g_\omega(x)&=\frac{2\pi^\omega}{\Gamma(\omega)}
 \left[x^{2-\omega}(1-x^2)^{\omega-1}
 -\omega x^{\omega-1}\int_{x^2}^1
 v^{1/2-\omega}(1-v)^{\omega-1}\,dv\right]\quad(0<x<1),\\
 h_\omega(x)&=\frac1x\sum_{n\leq x}c_\omega(n)g_\omega(n/x)
 \quad(x>1).
\end{align*}
Set $g_\omega=0$ on $(1,\infty)$, $h_\omega=0$ on $(0,1)$, and
\begin{equation}\label{eq:k}
 k(x)=e^{x/2}h_\omega(e^x),\qquad k(x)=0\quad(x<0).
\end{equation}
Values at the isolated singularities have no effect on any integral below.
For $t\geq0$, let $K_t$ be the integral operator on $L^2(-t,t)$ with
kernel $k(x+y)$. For odd $n\geq1$ define
\begin{equation}\label{eq:cycles}
 \tau_n(t)=\int_{(-t,t)^n}\prod_{j=1}^n k(x_j+x_{j+1})\,
 dx_1\cdots dx_n,\qquad x_{n+1}=x_1,
 \qquad
 m(t)=\exp\left(2\sum_{\substack{n\geq1\\n\text{ odd}}}
 \frac{\tau_n(t)}{n}\right).
\end{equation}
At $t=0$ the integrals are zero. We prove below that the series is locally
uniformly convergent and $m$ is positive and continuous. Define the entire
pair $(\A_t,\B_t)$ by
\begin{equation}\label{eq:canonical}
 \begin{gathered}
 \partial_t\A_t(z)=z m(t)^2\B_t(z),\qquad
 \partial_t\B_t(z)=-z m(t)^{-2}\A_t(z),
 \\
 (\A_0,\B_0)=\left(\frac{E+E^\sharp}{2},
 \frac{i(E-E^\sharp)}2\right).
 \end{gathered}
\end{equation}
The variable $t$ is logarithmic radius: $t=\log a$.

\begin{theorem}\label{thm:main}
Under \eqref{eq:hyp}, with the definitions above,
\begin{equation}\label{eq:limit}
 \A_t(z)\longrightarrow\xi(s_0),\qquad
 \B_t(z)\longrightarrow0
 \quad(t\longrightarrow\infty)
\end{equation}
locally uniformly for $z\in\C$. Moreover,
\begin{align}
 \int_0^\infty m(t)^{-2}\,dt
 &=\frac{\xi'(s_0)}{\xi(s_0)},\label{eq:firstmoment}\\
 \int_0^\infty m(t)^2\int_t^\infty m(u)^{-2}\,du\,dt
 &=\frac{\xi''(s_0)}{2\xi(s_0)}.\label{eq:secondmoment}
\end{align}
For every $R>0$ and $N>0$, as $t\to\infty$,
\begin{equation}\label{eq:rapid}
 \sup_{|z|\leq R}|\B_t(z)|=O_{R,N}(e^{-Nt}),\qquad
 \int_t^\infty m(u)^{-2}\,du=O_N(e^{-Nt}).
\end{equation}
For $\omega>1$, $m(t)$ is Suzuki's Fredholm determinant ratio at radius
$a=e^t$, and \eqref{eq:canonical} is his normalized arithmetic system.
\end{theorem}

Suzuki constructed the system for $\omega>1$ and posed its large-radius
limit immediately after Theorem 2.3 of \cite{Suzuki2012}. The kernel and
the original determinant construction are his. The reproducing-kernel
chain used below is also part of his general framework
\cite{Suzuki2025}. We include the approximation argument needed to define
the same arithmetic system under \eqref{eq:hyp} for all $\omega>0$.
The assertion concerns this boundary limit, and makes no assertion that
\eqref{eq:hyp} holds at all positive shifts.

\section{The causal operator and its finite compressions}

We use the Fourier convention
$\F f(z)=\int_\R f(x)e^{izx}\,dx$; its $L^2$ norm is $\sqrt{2\pi}$
times that of $f$. Inner products are linear in the first variable.
Reflection of a Fourier function means $RF(z)=F(-z)$.

\begin{lemma}\label{lem:kernel}
The function $k$ is real, is supported in $[0,\infty)$, and belongs
locally to $L^q$ for some $q>1$. For every sufficiently large $\sigma$,
\begin{equation}\label{eq:transform}
 \int_0^\infty |k(x)|e^{-\sigma x}\,dx<\infty,
 \qquad \int_0^\infty k(x)e^{izx}\,dx=\Theta(z)
 \quad(\Im z=\sigma).
\end{equation}
Under \eqref{eq:hyp}, $\Theta$ is inner in $\Hp$. The operator
\begin{equation}\label{eq:J}
 J=\F^{-1}M_\Theta R\F
\end{equation}
is a real, complex-linear, self-adjoint unitary involution. On compactly
supported functions its kernel, in the distributional and local integral
senses, is $k(x+y)$.
\end{lemma}

\begin{proof}
Near $x=n$ the only new summand in $h_\omega$ is
$O(|x-n|^{\omega-1})$; the remaining finitely many summands are locally
bounded. Choose $q>1$ such that $q(\omega-1)>-1$ when $\omega<1$.
This proves the local assertion, including after the change of variables
in \eqref{eq:k}.

For completeness, the Mellin identity underlying \eqref{eq:transform}
can be obtained without an inversion argument. Put
$\gamma(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)$. The beta integral
and Fubini give
\[
 \int_0^1g_\omega(x)x^s\,\frac{dx}{x}
 =\frac{\gamma(s-\omega)}{\gamma(s+\omega)},\qquad
 \sum_{n\geq1}\frac{c_\omega(n)}{n^s}
 =\frac{\zeta(s-\omega)}{\zeta(s+\omega)}
 \quad(\Re s>1+\omega).
\]
The same calculation with absolute values is convergent on this
half-plane: the Dirichlet series is absolutely convergent and the beta
integrals converge absolutely. Substitution $x\mapsto n/x$ in the
definition of $h_\omega$ yields
$\int_1^\infty h_\omega(x)x^{1-s}\,dx/x
=\xi(s-\omega)/\xi(s+\omega)$, with absolute convergence.
Taking $s=1/2-iz$ proves \eqref{eq:transform}. This is the transform
calculation of \cite[Proposition 2.1]{Suzuki2012}.

The hypotheses imply that $E$ has no zero in $\Hp$ and no real zero.
Use the genus-zero paired product for the even entire function
$v\mapsto\xi(1/2+v)$. Truncate its zeros in finite sets invariant under
$v\mapsto-v$ and conjugation. All zeros of the corresponding shifted
polynomials $E_j$ lie in the lower half-plane, because the same is true
of $E$. Each factor of $E_j^\sharp/E_j$ is, up to a constant of modulus
one, $(z-\bar\lambda)/(z-\lambda)$ with $\Im\lambda<0$.
Consequently $|E_j^\sharp/E_j|\leq1$ in $\Hp$. The paired products
converge locally uniformly, so $|\Theta|\leq1$ there. It is nonconstant
and has unimodular real boundary values, hence is inner and satisfies
$|\Theta|<1$ in $\Hp$.

On the real line, $|\Theta|=1$ and
$\Theta(z)\Theta(-z)=1$. These identities prove unitarity and $J^2=I$;
thus $J=J^*$. Reality follows from $\Theta(-x)=\overline{\Theta(x)}$.
Finally \eqref{eq:transform}, uniqueness of Fourier--Laplace transforms,
and approximation by compactly supported test functions identify the
kernel of \eqref{eq:J} with $k(x+y)$.
\end{proof}

In the rest of the paper $P_t$ denotes multiplication by $\mathbf1_{(-\infty,t)}$
on $H=L^2(\R)$. We also write $K_t=P_tJP_t$ on $P_tH$; its nonzero
part is the operator already defined on $L^2(-t,t)$.

\begin{lemma}\label{lem:strict}
For every finite $t\geq0$, $K_t$ is compact and $\|K_t\|<1$.
The function $t\mapsto K_t$, considered on $H$, is norm-continuous.
\end{lemma}

\begin{proof}
Causality makes the kernel vanish unless $x,y\in[-t,t]$.
Approximate $k$ in $L^1(0,2t)$ by smooth functions. Young's inequality
bounds the operator-norm difference by the $L^1$ difference. The
approximating kernels are Hilbert--Schmidt, proving compactness.

Since $J$ is unitary, $\|K_t\|\leq1$. If equality held, compactness
and self-adjointness would give a nonzero $f\in P_tH$ with
$K_tf=\pm f$. Equality of norms then implies $Jf\in P_tH$.
Causality shows that $Jf$ vanishes below $-t$, and applying the same
argument to $Jf$ shows that $f$ also vanishes below $-t$.
Their Fourier transforms $F$ and $G$ are nonzero entire functions of
exponential type. On the real axis, and therefore meromorphically,
\[
 G(z)=\frac{E^\sharp(z)}{E(z)}F(-z).
\]
Every zero of $E^\sharp$ is a zero of $G$, with its multiplicity,
because $E$ and $E^\sharp$ have no common zero. The number of these
zeros in a disk of radius $r$ is of order $r\log r$, by the
Riemann--von Mangoldt formula. A nonzero entire function of exponential
type has only $O(r)$ zeros in such disks, by Jensen's formula. This is
a contradiction. The assertion at $t=0$ is immediate.

On a bounded range $0\leq t\leq T$, $K_t=P_tK_TP_t$. Strong
continuity of $P_t$ and compactness of $K_T$ give norm continuity.
\end{proof}

\section{Weak kernels and the arithmetic normalization}

The details in this section ensure that no differentiability of the
singular kernel is assumed in the endpoint argument.

\begin{lemma}\label{lem:powers}
Fix $T<\infty$. There is an integer $b\geq2$ such that the kernels of
$K_t^b$, $0\leq t\leq T$, are uniformly bounded. If smooth causal
kernels $k_j$ converge to $k$ locally in $L^q$, their corresponding
$b$th powers converge uniformly as kernels on this parameter range.
Consequently the series in \eqref{eq:cycles} converges absolutely and
locally uniformly, and $m$ is positive and continuous.
\end{lemma}

\begin{proof}
Choose $b$ so that $p=b/(b-1)\leq q$. Truncate the kernels on a fixed
compact interval containing all sums in question. The absolute kernel
of a $b$fold product is bounded by a convolution of $b$ copies of this
truncation or its reflection. Iterated Young's inequality applies
because $b(1-1/p)=1$, and gives an $L^\infty$ bound. Expanding a
difference of two products into $b$ terms gives the asserted uniform
convergence, with a bound proportional to $\|k_j-k\|_p$.
In particular these powers converge in Hilbert--Schmidt norm.

For odd $n$, the linear change of variables
$r_j=x_j+x_{j+1}$ has determinant of absolute value two. It follows
that the cycle integral is absolutely convergent; its absolute value
is at most $\tfrac12\|k\|_{L^1(0,2T)}^n$. The same change of variables
proves convergence of each cycle integral under $L^1$ approximation.
It also proves continuity in $t$: the indicators of the transformed
domains converge almost everywhere, and the product of $|k(r_j)|$ is
an integrable majorant.

Write $\kappa=\|K_T\|<1$. For $n\geq2b$, the factorization
$K_t^n=K_t^bK_t^{n-2b}K_t^b$ gives
\[
 \|K_t^n\|_1\leq C_T\kappa^{n-2b}.
\]
Here $\|\cdot\|_1$ is trace norm. The cycle integral equals
$\tr K_t^n$: prove this first for smooth kernels and then use both
the trace-norm convergence of the factorization and the convergence
of the odd cycle integral just proved. This geometric bound proves
uniform summability of the odd tail. The finitely many remaining
cycles are continuous. The exponential in \eqref{eq:cycles} is
therefore finite, positive, and continuous.
\end{proof}

For use below let $\phi_\pm(t,\cdot)$ be the solution on $(-t,t)$ of
\begin{equation}\label{eq:fredholm}
 (I\pm K_t)\phi_\pm(t,\cdot)=k(t+\cdot),
\end{equation}
and extend it to all $x$ by
\begin{equation}\label{eq:extension}
 \phi_\pm(t,x)=k(x+t)\mp
 \int_{-t}^t k(x+y)\phi_\pm(t,y)\,dy.
\end{equation}
For large $\Im z$ define
\begin{equation}\label{eq:Fpm}
 F_+(t,z)=e^{izt}+\int_t^\infty\phi_+(t,x)e^{izx}\,dx,
 \qquad
 F_-(t,z)=e^{izt}-\int_t^\infty\phi_-(t,x)e^{izx}\,dx.
\end{equation}

\begin{proposition}\label{prop:weak}
Equation \eqref{eq:fredholm} has a unique $L^1(-t,t)$ solution,
and the integrals in \eqref{eq:Fpm} converge absolutely on a sufficiently
high horizontal line. The solution of \eqref{eq:canonical} satisfies
\begin{equation}\label{eq:AF}
 \A_t(z)=\tfrac12m(t)E(z)F_+(t,z),\qquad
 \B_t(z)=\tfrac{i}{2m(t)}E(z)F_-(t,z)
\end{equation}
on that line. When $\omega>1$, these are Suzuki's formulas and
$m(t)=\det(I+K_t)/\det(I-K_t)$ in the classical Fredholm sense.
\end{proposition}

\begin{proof}
The bounded-kernel assertion in Lemma \ref{lem:powers} shows that
$K_t^b:L^1(-t,t)\to L^2(-t,t)$ is bounded. The finite resolvent
identity
\begin{equation}\label{eq:resolventL1}
 (I\pm K_t)^{-1}f
 =\sum_{j=0}^{b-1}(\mp K_t)^jf
 +(I\pm K_t)^{-1}_{L^2}(\mp K_t)^bf
\end{equation}
defines a bounded inverse on $L^1$. Uniqueness follows as well: an
$L^1$ null vector is, after applying $K_t^b$, an $L^2$ null vector.
The weighted $L^1$ estimate in Lemma \ref{lem:kernel} and Fubini applied
to \eqref{eq:extension} prove the asserted absolute convergence.

Choose real smooth nonnegative functions $\rho_j$, of integral one,
supported in $(0,1/j)$, and put $k_j=\rho_j*k$. These kernels are
smooth and causal, converge locally in $L^q$, and converge in the
weighted $L^1$ norm of \eqref{eq:transform}. On every fixed range
$0\leq t\leq T$, their compressions converge uniformly in operator
norm to $K_t$ and hence eventually have norm at most some $\kappa_T<1$.
Lemma \ref{lem:powers} and its proof show that their odd-cycle ratios
$m_j$ converge uniformly to $m$.

Formula \eqref{eq:resolventL1}, the convergence of the $b$th powers
as maps $L^1\to L^2$, and the uniform $L^2$ resolvent bound show that
the inverses converge on $L^1$, uniformly for $0\leq t\leq T$.
The sources $k_j(t+\cdot)$ converge in $L^1$ uniformly in this range.
Thus $\phi_{\pm,j}$ converge in $L^1(-t,t)$ uniformly in $t$.
Using \eqref{eq:extension} and weighted Fubini, their tails converge
in weighted $L^1$ as well. Consequently $F_{\pm,j}\to F_\pm$
uniformly on a high line, locally in $t$.

We record the smooth calculation to specify all signs and scale
factors. Put $q_j(t)=\phi_{+,j}(t,t)+\phi_{-,j}(t,t)$.
Differentiating \eqref{eq:fredholm} and integrating by parts gives
\[
 \partial_t\phi_{+,j}=\partial_x\phi_{-,j}-q_j\phi_{+,j},
 \qquad
 \partial_t\phi_{-,j}=\partial_x\phi_{+,j}+q_j\phi_{-,j}.
\]
There is no lower boundary term, since the kernel is causal and smooth.
The usual differentiable Fredholm determinant formula, or its
convergent trace series, gives $m_j'/m_j=q_j$. Integrating the last
two identities against $e^{izx}$ over $(t,\infty)$ yields
\[
 \partial_tF_{+,j}=izF_{-,j}-q_jF_{+,j},\qquad
 \partial_tF_{-,j}=izF_{+,j}+q_jF_{-,j}.
\]
Hence the two expressions on the right of \eqref{eq:AF}, with
subscript $j$, solve \eqref{eq:canonical} with coefficient $m_j$.
At $t=0$ their initial values are
\[
 \tfrac12(E+\widehat\rho_jE^\sharp),\qquad
 \tfrac i2(E-\widehat\rho_jE^\sharp),
 \qquad \widehat\rho_j(z)=\int\rho_j(x)e^{izx}\,dx.
\]
These are entire and converge locally uniformly to the initial values
in \eqref{eq:canonical}. Continuous dependence for the integral form
of the linear differential system, using uniform convergence of
$m_j$ and $m_j^{-1}$ on bounded intervals, now proves convergence
of these solutions locally uniformly in $(t,z)$. Comparison on the
high line proves \eqref{eq:AF}.

If $\omega>1$, $k$ is continuous, and the classical Fredholm
determinants of the smooth approximations converge to those of $K_t$.
Their logarithmic ratio is exactly the odd trace series. This proves
the final assertion and the agreement of the solution normalizations.
The unitary change of variables from the multiplicative formulation is
$Uf(x)=e^{x/2}f(e^x)$; its source factor $e^{t/2}$ is the $\sqrt a$
factor in Suzuki's tail integrals.
\end{proof}

\section{The reproducing identity}

Define the closed subspace and its orthogonal projection by
\[
 V_t=\ker P_t\cap\ker P_tJ,\qquad \Pi_t=\operatorname{proj}_{V_t}.
\]
For $z\in\Hp$ put
$e_z^t(x)=\mathbf1_{(t,\infty)}(x)e^{izx}$,
$Y_z^t=\Pi_te_z^t$, and
\begin{equation}\label{eq:j}
 j_t(z,w)=\frac1{2\pi}\langle Y_z^t,Y_w^t\rangle.
\end{equation}
In particular,
\begin{equation}\label{eq:jbound}
 0\leq j_t(iy,iy)\leq\frac{e^{-2ty}}{4\pi y}\quad(y>0).
\end{equation}

\begin{proposition}\label{prop:reproducing}
For $t\geq0$ and $z,w\in\Hp$,
\begin{equation}\label{eq:reproducing}
 E(z)\overline{E(w)}j_t(z,w)
 =\frac{\B_t(z)\overline{\A_t(w)}
 -\A_t(z)\overline{\B_t(w)}}{\pi(z-\bar w)}.
\end{equation}
\end{proposition}

\begin{proof}
We give a proof that uses only the local integrability already established.
Fix $t$, write $P=P_t$ and $K=PJP$, and, initially on a high line, put
\[
 u=PJe_z^t,\qquad a=(I-K^2)^{-1}u.
\]
The projection has the explicit formula
\begin{equation}\label{eq:Y}
 Y_z^t=e_z^t-Ja+Ka.
\end{equation}
Indeed, $P$ and $PJ$ annihilate the right side, and the difference
from $e_z^t$ lies in $PH+JPH$. This sum is closed: the Gram matrix
of $(b,c)\mapsto b+Jc$ is
$\left(\begin{smallmatrix}I&K\\K&I\end{smallmatrix}\right)$,
which is invertible by Lemma \ref{lem:strict}.

The functions in \eqref{eq:Y} have right limits at $x=t$. To see this,
the high-line formula
\[
 Je_z^t(x)=e^{-izx}\int_{x+t}^\infty k(r)e^{izr}\,dr
\]
is continuous on bounded $x$ intervals, with $k=0$ on negative arguments.
The source $u$ is bounded on $[-t,t]$. Expanding $(I-K^2)^{-1}$ a
finite number of times and using Lemma \ref{lem:powers} shows that
$a$ and $Ka$ are bounded on that interval. For $x<-t$, $a=u$ and
$Ka=0$. Finally, translations are continuous in local $L^1$, so
convolution of the local kernel with these bounded functions is
continuous near $x=t$.

Let $h(x)=k(t+x)$ on $x<t$, and use bilinear integral pairings in
the next three formulas. The boundary values are
\[
 Y_z^t(t+)=e^{izt}-\langle h,a\rangle,\qquad
 (JY_z^t)(t+)=Je_z^t(t)+\langle h,Ka\rangle.
\]
Fubini in \eqref{eq:extension} and symmetry of the resolvent give
\begin{align*}
 \int_t^\infty\phi_+(t,x)e^{izx}\,dx
 &=Je_z^t(t)-\langle h,(I-K)a\rangle,\\
 \int_t^\infty\phi_-(t,x)e^{izx}\,dx
 &=Je_z^t(t)+\langle h,(I+K)a\rangle.
\end{align*}
These identities remain valid with $h\in L^1$. Indeed, the adjoint
of the bounded $L^1$ inverse in \eqref{eq:resolventL1} is the bounded
$L^\infty$ inverse of the same symmetric kernel. On $L^2\cap L^\infty$
it agrees with the $L^2$ inverse. Thus its application to the bounded
source $u$ on $[-t,t]$ gives $(I\mp K)a$, and the asserted duality
is legitimate. All kernel interchanges are absolutely convergent
by the $L^1$ kernel and bounded second factor.
Thus
\begin{equation}\label{eq:traces}
 F_+(t,z)=Y_z^t(t+)+(JY_z^t)(t+),\qquad
 F_-(t,z)=Y_z^t(t+)-(JY_z^t)(t+).
\end{equation}

We next differentiate the projection without differentiating $k$.
For $\delta>0$ let $Q_\delta=\mathbf1_{(t,t+\delta)}$ and
\[
 L_\delta:V_t\longrightarrow Q_\delta H\oplus Q_\delta H,
 \qquad f\longmapsto(Q_\delta f,Q_\delta Jf).
\]
Then $V_{t+\delta}=\ker L_\delta$ inside $V_t$, and
\begin{equation}\label{eq:gramsmall}
 L_\delta L_\delta^*=I+o(1)
 \quad\text{in operator norm as }\delta\downarrow0.
\end{equation}
Here are the details of the latter assertion. Without $\Pi_t$ in
the adjoint synthesis map, the diagonal blocks are $I$ and the
off-diagonal blocks are $Q_\delta JQ_\delta=o(1)$. Projection of
$b+Jc$ onto $PH+JPH$ has norm at most
$C_t\|PJQ_\delta\|(\|b\|+\|c\|)$ by the invertible Gram matrix.
Both $PJQ_\delta$ and $Q_\delta JQ_\delta$ are compressions of the
fixed compact $K_{t+1}$, with a factor $Q_\delta$ tending strongly
to zero. Their norms therefore tend to zero, proving
\eqref{eq:gramsmall}.

For small $\delta$, the projection onto the orthogonal complement
of $\ker L_\delta$ in $V_t$ is
$L_\delta^*(L_\delta L_\delta^*)^{-1}L_\delta$. Also the projections
of $e_z^t$ and $e_z^{t+\delta}$ onto $V_{t+\delta}$ agree by support.
The right traces and \eqref{eq:gramsmall} consequently imply
\begin{equation}\label{eq:kernelderivative}
 \partial_t^+\langle Y_z^t,Y_w^t\rangle
 =-Y_z^t(t+)\overline{Y_w^t(t+)}
 -(JY_z^t)(t+)\overline{(JY_w^t)(t+)}.
\end{equation}
Indeed the observation vectors have norm $O(\delta^{1/2})$, so
replacing the inverse Gram operator by $I$ changes their pairing by
$o(\delta)$.

Use \eqref{eq:traces} and \eqref{eq:AF} in
\eqref{eq:kernelderivative}. The right derivative of the left side
of \eqref{eq:reproducing} is
\[
 -\frac1\pi\left(m(t)^{-2}\A_t(z)\overline{\A_t(w)}
 +m(t)^2\B_t(z)\overline{\B_t(w)}\right).
\]
Direct differentiation using \eqref{eq:canonical} gives the same
derivative for its right side. Both sides are continuous in $t$:
for the projections this follows from strong continuity of $P_t$
and norm continuity of $K_t$. More explicitly, for a fixed $f\in H$ put
$c_t=(I-K_t^2)^{-1}(P_tJf-K_tP_tf)$ and $b_t=P_tf-K_tc_t$.
The Gram-matrix formula is $\Pi_tf=f-b_t-Jc_t$, which is strongly
continuous in $t$.
The displayed right derivative is continuous. A continuous function
with continuous right derivative obeys the fundamental theorem of
calculus (subtract the integral and use the elementary zero-right-
derivative criterion). Thus equality at $t=0$ implies equality at
every $t$.

At $t=0$, the Fourier image of $V_0$ is
$H^2(\Hp)\ominus\Theta H^2(\Hp)$: Fourier transformation sends
right support to $H^2(\Hp)$ and reflection sends it to $H^2(\C_-)$.
The Hardy reproducing formula, followed by orthogonal projection,
gives
\[
 j_0(z,w)=\frac{i}{2\pi}\frac{1-\Theta(z)\overline{\Theta(w)}}{z-\bar w}.
\]
This is \eqref{eq:reproducing} for the initial pair in
\eqref{eq:canonical}. We have proved the identity on high lines.
Both sides are holomorphic in $z$ and antiholomorphic in $w$ on
$\Hp$, so the identity theorem proves it throughout that domain.
\end{proof}

\section{Normal convergence and the terminal equation}

Put $c=\xi(s_0)>0$. The positivity follows, for example, from the
standard positive theta-integral representation of $\xi$ on the real
axis. The differential system gives, for every $t$,
\begin{equation}\label{eq:normalization}
 \A_t(0)=c,\qquad \B_t(0)=0.
\end{equation}
It also preserves real entire coefficients and the respective even
and odd parities. On every finite interval its transfer matrix has
exponential type in $z$, as follows by iteration of its integral
equation. Hence $\A_t,\B_t$ have order at most one. They have no
common zero: otherwise uniqueness of the system backward to $t=0$
would contradict \eqref{eq:hyp}.

\begin{lemma}\label{lem:HB}
For every finite $t$, $G_t=\A_t-i\B_t$ satisfies the strict
Hermite--Biehler inequality $|G_t^\sharp(z)|<|G_t(z)|$ in $\Hp$.
Both $\A_t$ and $\B_t$ have only real zeros, and
\begin{equation}\label{eq:products}
 |\A_t(z)|\leq\A_t(i|z|),\qquad
 |\B_t(z)|\leq|\B_t(i|z|)|,\qquad
 \A_t(iy)\geq c\quad(y\geq0).
\end{equation}
\end{lemma}

\begin{proof}
The diagonal of \eqref{eq:reproducing} is nonnegative. It implies
$|G_t^\sharp|\leq|G_t|$ on $\Hp$. If $G_t$ had an upper-half-plane
zero, so would $G_t^\sharp$, contrary to the absence of common zeros.
Thus $G_t^\sharp/G_t$ is a Schur function. If equality of its
modulus held at an interior point, the maximum principle would make
it a unimodular constant. Its value at zero is one, by
\eqref{eq:normalization}, so $\B_t$ would vanish identically.
Then $\A_t$ would be zero-free, even, and of order at most one.
Hadamard factorization would make it the constant $c$.
Transferring this constant pair back to $t=0$ would make $E$ of
exponential type. This is impossible: Stirling's formula on
$E(iy)=\xi(s_0+y)$ gives
$\log|E(iy)|=\tfrac12y\log y+O(y)$.

If $\A_t$ or $\B_t$ had a nonreal zero, the strict inequality or
its reflection would fail there. Their zeros are therefore real.
For an even real entire function of order at most one, pairing the
real zeros gives
\[
 \A_t(z)=c\prod_n(1-z^2/a_n^2),\qquad a_n>0.
\]
This follows also by applying the genus-zero factorization to the
entire function of $z^2$, whose order is at most one half.
The analogous factorization for $\B_t$ includes its odd monomial
at zero. Each factor satisfies
$|1-z^2/a_n^2|\leq1+|z|^2/a_n^2$. These factorizations prove
\eqref{eq:products}.
\end{proof}

For $y>0$ write
\[
 a_t(y)=\A_t(iy),\qquad b_t(y)=\B_t(iy)/i.
\]
Both quantities are real. Lemma \ref{lem:HB} gives $a_t(y)\geq c$;
its strict inequality, applied at $iy$, gives $b_t(y)>0$.
The canonical equations become
\begin{equation}\label{eq:imaginary}
 \partial_ta_t(y)=-y m(t)^2b_t(y),\qquad
 \partial_tb_t(y)=-y m(t)^{-2}a_t(y).
\end{equation}
In particular,
\begin{equation}\label{eq:amonotone}
 c\leq a_t(y)\leq a_0(y),\qquad a_t(y)\text{ decreases in }t.
\end{equation}
The diagonal of \eqref{eq:reproducing}, together with
\eqref{eq:jbound}, gives
\begin{equation}\label{eq:bdecay}
 0<b_t(y)\leq\frac{|E(iy)|^2}{4c}e^{-2ty}.
\end{equation}

\begin{lemma}\label{lem:normal}
The functions $\A_t$ converge locally uniformly to an even entire
function $\A_\infty$ of order at most one. The functions $\B_t$
converge locally uniformly to zero, with the first estimate in
\eqref{eq:rapid}.
\end{lemma}

\begin{proof}
For $|z|\leq R$, \eqref{eq:products} and \eqref{eq:amonotone}
bound $|\A_t(z)|$ by $a_0(R)$. Montel's theorem gives normality.
Every subsequential limit has the same values on the positive
imaginary axis, by monotonicity. The identity theorem makes the
limit unique and proves local uniform convergence of the whole
family. The global bound
$|\A_\infty(z)|\leq a_0(|z|)$ shows that its order is at most one.

The paired product for $\B_t$ shows that $b_t(y)$ is increasing
in $y>0$. Given $R,N$, choose $y>\max(R,N/2)$. Then
$\sup_{|z|\leq R}|\B_t(z)|\leq b_t(y)$, and
\eqref{eq:bdecay} proves the claimed estimate.
\end{proof}

Integrating the second equation in \eqref{eq:imaginary} and using
\eqref{eq:bdecay} gives
\begin{equation}\label{eq:bint}
 b_t(y)=y\int_t^\infty m(u)^{-2}a_u(y)\,du.
\end{equation}
It follows that
\begin{equation}\label{eq:firstfinite}
 \int_t^\infty m(u)^{-2}\,du\leq\frac{b_t(y)}{yc}<\infty.
\end{equation}
Choosing $y$ arbitrarily large proves the second estimate in
\eqref{eq:rapid}. Substitution in the first equation in
\eqref{eq:imaginary}, followed by Tonelli, gives
\begin{equation}\label{eq:C}
 C:=\int_0^\infty m(v)^2\int_v^\infty m(u)^{-2}\,du\,dv
 \leq\frac{a_0(y)-c}{cy^2}<\infty.
\end{equation}

For arbitrary $z\in\C$, boundedness of $\A_u(z)$ and
\eqref{eq:firstfinite} justify integrating the second canonical
equation from $t$ to infinity. Then \eqref{eq:C} justifies integrating
the first one. We obtain
\begin{align}
 \B_t(z)&=z\int_t^\infty m(u)^{-2}\A_u(z)\,du,\label{eq:Bterminal}\\
 \A_t(z)&=\A_\infty(z)-z^2\int_t^\infty m(v)^2
 \int_v^\infty m(u)^{-2}\A_u(z)\,du\,dv.\label{eq:Aterminal}
\end{align}
All integrals converge absolutely, locally uniformly in $z$.

\begin{proof}[Proof of Theorem \ref{thm:main}]
Suppose $\A_\infty(z_0)=0$. Choose $T$ so large that
\[
 \alpha:=|z_0|^2\int_T^\infty m(v)^2
 \int_v^\infty m(u)^{-2}\,du\,dv<1.
\]
The finite number $M=\sup_{u\geq T}|\A_u(z_0)|$ then satisfies
$M\leq\alpha M$ by \eqref{eq:Aterminal}. Hence $M=0$.
Equation \eqref{eq:Bterminal} also makes $\B_t(z_0)=0$ for $t\geq T$,
contradicting backward uniqueness and the absence of a common
initial zero. Thus $\A_\infty$ is zero-free. It is even and of
order at most one, so Hadamard factorization makes it constant.
Its value at zero is $c$. This proves \eqref{eq:limit}; the decay
statements were proved above.

Differentiate \eqref{eq:Bterminal} at zero, using its locally
uniform absolute convergence. Since $\B_0'(0)=\xi'(s_0)$ and
$\A_u(0)=c$, this gives \eqref{eq:firstmoment}. Finally,
\eqref{eq:Aterminal} at $t=0,z=iy$ gives
\[
 \frac{a_0(y)-c}{y^2}
 =\int_0^\infty m(v)^2\int_v^\infty m(u)^{-2}a_u(y)\,du\,dv.
\]
For $0<y\leq y_1$, the factor $a_u(y)$ lies between $c$ and
$a_0(y_1)$ and tends to $c$ as $y\downarrow0$. Dominated convergence,
using \eqref{eq:C}, shows that the right side tends to $cC$.
The left side tends to $\xi''(s_0)/2$. This proves
\eqref{eq:secondmoment}.
\end{proof}

\end{document}